\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\allowdisplaybreaks[2]
\title[A third isomorphism class of planar Lipschitz spaces]
{A third isomorphism class of Lipschitz spaces over planar sets}
\author{Samir Hamad}
\email{hamad@math.uni-kiel.de}
\date{December 21, 2026}

\begin{document}
\begin{abstract}
Let $K$ consist of the sums $\sum_{j\ge1}\omega_j2^{-j(j+5)/2}$
with $\omega_j\in\{0,1\}$. We prove that the real Lipschitz space
of $[0,1]\times K$ is isomorphic to neither the Lipschitz space
of the line nor that of the plane. The obstruction for the plane
comes from testing gradients on the square against plane waves.
The argument uses finite trees and does not require the operators
to be weak-star continuous.
\end{abstract}
\maketitle

\section{Introduction}

For a pointed metric space $(S,d,0)$ let $\operatorname{Lip}_0(S)$
be the real Banach space of functions $f:S\to\mathbb R$ vanishing
at $0$ for which
\[
        \|f\|_{\rm Lip}=\sup_{x\ne y}\frac{|f(x)-f(y)|}{d(x,y)}
                     <\infty .
\]
We write $\cong$ for linear isomorphism of Banach spaces.
All subsets of Euclidean space carry the Euclidean metric.

Aliaga proved that a non-porous subset of $\mathbb R^n$ has
Lipschitz space isomorphic to $\operatorname{Lip}_0(\mathbb R^n)$
and asked whether the line and the plane exhaust the isomorphism
types arising from infinite planar sets \cite[Question~3]{Aliaga}.
Kania and K\k{a}kol \cite[Theorem~A and Section~6]{KK} singled
out products of an interval and a Cantor set. Their result excludes
the isomorphism type of the line for such products. We give a
negative answer to the dichotomy question.

\begin{theorem}\label{thm:main}
Let
\[
 K=\left\{\sum_{j=1}^\infty\omega_j2^{-j(j+5)/2}:
                      \omega_j\in\{0,1\}\right\},
       \qquad M=[0,1]\times K .
\]
Then $M$ is compact and
\[
 \operatorname{Lip}_0(M)\not\cong\operatorname{Lip}_0(\mathbb R),
 \qquad
 \operatorname{Lip}_0(M)\not\cong\operatorname{Lip}_0(\mathbb R^2).
\]
\end{theorem}

We include a direct proof of the first assertion about isomorphism
types. It uses the same finite trees as the proof of the second.
The latter proof rules out even a complemented copy of
$\operatorname{Lip}_0([0,1]^2)$ in $\operatorname{Lip}_0(M)$.

The oscillatory tests are motivated by Hamad's argument
\cite{Hamad} for embeddings of Lipschitz-free spaces over Euclidean
spaces. In the present problem an isomorphism need have no
prescribed action on a predual. We pass to finite trees by local
reflexivity. The gradients of the resulting operators are described
by a joint law of a point $x$ of the square and a path in a tree.
The marginal on paths can be very different from the probability
weights defining the tree. Lemma~\ref{lem:reset} gives a change of
representation that controls the squared increments at successive
stopping times.

Here is the main step of the argument. Fix a fine dyadic grid on
the square. Along a path, monitor the conditional probability of
the grid square containing $x$. Split the value of an admissible
function into its value just before this probability first reaches
a threshold, its increment at that time, and the change still to
come. The first term is controlled by Fourier averaging. For the
increment we approximate a prescribed distribution of edge values
by the image of a cube, using the special local equations of our
trees. For the last term the conditional direction of the vector
in the gradient representation becomes decisive. The proof uses
several finer grids to recover that direction while keeping the
original frequency range fixed.

Constants denoted by $C$ may change from line to line. Dependence
on a parameter is indicated when relevant.

\section{A product with a Cantor set}\label{sec:model}

For the set in Theorem~\ref{thm:main} put $k_i=2^{i+2}$, $r_0=1$, and $r_i=r_{i-1}/k_i$ for $i\ge1$.
Let
\[
  K=\left\{\sum_{i\ge1}\omega_i r_i:\ \omega_i\in\{0,1\}\right\},
  \qquad M=[0,1]\times K.
\]
Write $K_n$ for the set of sums truncated after $n$ terms and put
$M_n=([0,1]\cap r_n\mathbb Z)\times K_n$. The origin is the
distinguished point. Uniform convergence of the defining series on the
compact binary product shows that $K$ and $M$ are compact. Two vertical coordinates first differing at $i$
have distance between $6r_i/7$ and $8r_i/7$.

The sets $M_n$ increase to a dense subset of $M$. The simultaneous
restriction map into
$\big(\bigoplus_n\operatorname{Lip}_0(M_n)\big)_{\ell_\infty}$
is an isometry with a contractive left inverse. Indeed, take the
limit along a fixed free ultrafilter on $\mathbb N$ at each point
of $\bigcup_n M_n$, then extend by continuity. Each such point
belongs to all sufficiently large grids. Conversely each restriction to
$M_n$ has a uniformly bounded linear right inverse. Interpolate
linearly in the first coordinate and truncate the vertical coordinate
after $n$ digits. The vertical distance estimate gives the bound.

\begin{lemma}\label{lem:model}
For every $n$, $\operatorname{Lip}_0(M_n)$ is uniformly isomorphic
to a uniformly complemented subspace of a finite scalar martingale
space of the following form. The root value is arbitrary. Each
nonterminal node has equally likely children and the admissible
vectors of increments at that node are the ranges of projections on
the corresponding $\ell_\infty$ spaces of norm at most $3$.
The norm is the supremum of the absolute terminal values.
\end{lemma}

\begin{proof}
A node of level $i$ consists of a grid interval $I$ of length $r_i$
and a word $w\in\{0,1\}^i$. At a node of level $i-1$ write $k=k_i$,
let $x_0,\dots,x_k$ be the consecutive grid points of mesh $r_i$
in $I$, and label the children $(j,b)$, $1\le j\le k$, $b=0,1$,
by $([x_{j-1},x_j],wb)$. Give the node a value $g$ and auxiliary
values $h_0,\dots,h_k$. The child values must satisfy
\begin{equation}\label{eq:localmodel}
 \frac1{2k}\sum_{j,b}g_{j,b}=g,\qquad
 g_{j,1}-g_{j,0}=h_j-h_{j-1}\quad(1\le j\le k).
\end{equation}
Nodes of level $n$ have no auxiliary values. Use the maximum of
$|g|$ and $|h_j|$ over all nodes as norm.

To obtain a scalar martingale, adjoin $2(k+1)$ terminal
children with values $g\pm h_j$ at each nonterminal node, and use
the uniform law on all its children. The terminal norm is equivalent
to the given norm with constants $1$ and $2$. To project arbitrary
increments onto the allowed subspace, recover $h_j$ by half the
difference on each auxiliary pair. For each ordinary pair take
its average $a_j$ and return
\[
  a_j-\frac1k\sum_{\ell=1}^k a_\ell
     +(2b-1)\frac{h_j-h_{j-1}}2
\]
on child $(j,b)$. Return $\pm h_j$ on the auxiliary children.
This is a projection of norm at most $3$.

Impose now the additional condition that, for fixed $w$, the two
values of $h$ at a shared endpoint of consecutive intervals agree.
For $f\in\operatorname{Lip}_0(M_n)$ let $F_w(x)$ be the average
of $f(x,y)$ over the rows with prefix $w$. Set
\[
 g(I,w)=\frac{F_w(\sup I)-F_w(\inf I)}{|I|},\qquad
 h_j=\frac{F_{w1}(x_j)-F_{w0}(x_j)}{r_i}.
\]
Both types of entries are bounded by $\|f\|_{\rm Lip}$, by matching
equal tails in the two row averages. They satisfy
\eqref{eq:localmodel} and the endpoint condition.

Conversely, reconstruct the endpoint values of $F_\varnothing$
from the root slope, up to a common constant. At a node with given
endpoint values, subdivide $F_w$ using the slopes
$(g_{j,0}+g_{j,1})/2$. Then set
\[
 F_{wb}(x_j)=F_w(x_j)+(2b-1)r_i h_j/2.
\]
The two identities in \eqref{eq:localmodel} give the prescribed
right endpoint of $F_w$ and all the prescribed child slopes.
The endpoint condition makes the values single-valued. This
recursion yields $f$ after normalizing at the origin. Its row
averages agree with all values used in the recursion.
For data of norm at most one, the final rows are $1$-Lipschitz,
and so are all row averages. It follows by using a nearest grid
point of mesh $r_i$ that $|F_{w1}(x)-F_{w0}(x)|\le 2r_i$ on
the entire final mesh. Since $F_w=(F_{w0}+F_{w1})/2$, two rows first
differing at $i$ differ pointwise by at most $2\sum_{\ell\ge i}r_\ell$.
The vertical distance estimate gives a uniform Lipschitz bound.

Finally, the endpoint condition defines a uniformly complemented
subspace. Replace each shared pair by its average. On each interval
add to the original $h_j$ the affine interpolation $d_j$ of the two
endpoint corrections, taking zero correction at a free endpoint.
For data of norm at most one, $|d_j-d_{j-1}|\le 2/k_i$. Leave the
root fixed and propagate the corrections $c$ of the ordinary node
values downwards by
\[
  c_{j,b}=c+(2b-1)(d_j-d_{j-1})/2 .
\]
This maintains \eqref{eq:localmodel} and gives
$|c_{j,b}|\le\sum_{\ell\ge1}1/k_\ell$. The resulting bounded linear
map fixes all data satisfying the endpoint condition, as required.
\end{proof}

\begin{lemma}\label{lem:notinfty}
$\operatorname{Lip}_0(M)$ is not isomorphic to
$\operatorname{Lip}_0(\mathbb R)$.
\end{lemma}

\begin{proof}
On the uniform binary cube $\{0,1\}^{2n}$ let $E_j$ denote
conditional expectation onto the first $j$ bits, with $E_0$ the
mean. Put
\[
 Z_n=\{z:\ E_{2i}z=E_{2i-1}z,\ 1\le i\le n\}
 \subset\ell_\infty(\{0,1\}^{2n}).
\]
We first exhibit $Z_n$ uniformly complemented in the endpoint
subspace above. At level $i$ encode the two new bits by the half
of $\{1,\ldots,k_i\}$ containing $j$ and by $b$. Assign to $g$
the conditional average of $z$ on the corresponding prefix and
set every $h$ to zero. This is an isometry for the maximum norm
on the data and satisfies all endpoint and node conditions.

For the left inverse, average the ordinary terminal $g$ values
over all choices of the indices $j$ in the indicated halves, thus
obtaining a function $z$ on the cube. For data of norm at most one,
$\|z\|_\infty\le1$. The first identity in \eqref{eq:localmodel}
identifies $E_{2i}z$ with the corresponding average of the
level-$i$ values. At a fixed parent, averaging the second identity
over either half gives a difference of absolute value at most
$4/k_i$, by telescoping. Thus
\[
  \|(E_{2i}-E_{2i-1})z\|_\infty\le 2/k_i.
\]
It follows that sending the data to
\[
 P_nz=z-\sum_{i=1}^n(E_{2i}-E_{2i-1})z
\]
is a uniformly bounded left inverse with values in $Z_n$.

Every projection of the cube's $\ell_\infty$ onto $Z_n$ has norm
at least $n/4$. Indeed, averaging its conjugates by bit flips gives
a translation-invariant projection of no larger norm. Since the
Walsh characters span the one-dimensional joint eigenspaces of
the translations, this projection is diagonal on them. Its range
is spanned by the constants and the characters with odd last index.
It must therefore equal $P_n$. At the origin, the kernel of
$P_n=E_0+\sum_{i=1}^n(E_{2i-1}-E_{2i-2})$ with respect to uniform
probability is at least $2^{2i-2}$ on the event that the first
nonzero bit occurs at $2i$. This event has probability $2^{-2i}$.
The $L^1$ norm of the kernel is consequently at least $n/4$.

Differentiation identifies $\operatorname{Lip}_0(\mathbb R)$
isometrically with $L^\infty(\mathbb R)$, an injective Banach space.
An isomorphism as in the statement would make all the $Z_n$
uniformly complemented in this space, by the right inverses of
restriction to $M_n$ and the construction above. Extending the
embeddings of $Z_n$ to the ambient cubes by injectivity and composing
with their left inverses contradicts the projection lower bound.
\end{proof}

\section{A change of the terminal measure}\label{sec:reset}

Consider a finite forest $\mathcal T$ of rooted trees. At each
nonterminal vertex $v$ we prescribe a linear subspace $D_v$ of
the mean-zero vectors on its children, for some strictly positive
probability weights. Write $W(\mathcal T)$ for the space of scalar
functions $g$ on the vertices satisfying
\[
              (g(c)-g(v))_{c\text{ child of }v}\in D_v .
\]
The norm is the supremum of the absolute values, equivalently
the supremum on the terminal vertices. We call such functions
admissible. An increment vector may be multiplied by a scalar chosen
at its parent. In particular stopping preserves admissibility.
A stopping time is taken with respect to the successive vertices
of a path, with its initial vertex known. Paths are continued
constantly after termination.

For any vertex $r$ let $\mathcal T_r$ be the full subtree starting
at $r$. Form the disjoint union
$\mathcal S=\coprod_{r\in\mathcal T}\mathcal T_r$, with the same
local restrictions, and write $Jg=(g|_{\mathcal T_r})_r$.
Observations at interior vertices are allowed. Equivalently, one
may give each such vertex an extra terminal child with increment
identically zero and rescale the old probabilities proportionally.
We use this convention throughout for paths observed at interior
vertices. The path follows ordinary vertices up to the observation
and then takes the extra edge. Thus stopping at a vertex and
observing that the path has ended are distinct operations.

\begin{lemma}\label{lem:reset}
Given any probability $\nu$ on the terminal vertices of $\mathcal T$,
there are a probability $\nu'$ on the vertices of $\mathcal S$ and
a linear map $F:W(\mathcal S)\to W(\mathcal T)$ with $FJ=I$ and
$\|F\|\le 5$. Its terminal values have a representation
\[
 (Fz)(e)=\sum_{y\in\mathcal S} a_{e,y} z(y),\qquad
 \sum_e \nu(e)|a_{e,y}|\le 5\nu'(y).
\]
For every $z\in W(\mathcal S)$ and every increasing finite sequence
$(s_i)$ of stopping times,
\begin{equation}\label{eq:stopped}
 \mathbb E_{\nu'}\sum_i |z_{s_{i+1}}-z_{s_i}|^2
                  \le 32\|z\|^2 .
\end{equation}
Here a sampled vertex is the end of the observed path, and the
sum is over consecutive stopping times.
\end{lemma}

\begin{proof}
A partition of the forest into successive blocks is specified by
cuts at nonterminal vertices, with all original roots counted as
cuts. A one-point tree has a single block of length zero. The block starting at a cut $r$ ends on each path at the next
cut or the terminal vertex, whichever comes first. The endpoint of
one block may thus be the initial point of the next. On each block
we shall use an admissible function $G$, starting at zero, with
\[
 -1\le G\le 20,\qquad 16\le G\le20
                      \quad\text{at each next cut}.
\]
For a terminal vertex $e$ enumerate its blocks backwards by
$j=0,1,\ldots$, and denote their initial and final vertices by
$r_j,b_j$, respectively. Thus $b_0=e$. Fix a partition $\pi$.
Let $w_0=1$ and $w_j=4^{1-j}$ for $j\ge1$. On the copies of the
subtrees put the positive measure
\[
 m_\pi=\sum_e\nu(e)\sum_j w_j
        \big(\delta_{(r_j,b_j)}+\delta_{(r_j,r_j)}\big).
\]
Its mass is between $2$ and $14/3$.

First we choose a distribution on partitions. A test consists of
an admissible $z$ of norm at most one on $\mathcal S$, and a
sequence of stopping times. The tests on the different copies may
be chosen independently. At a vertex $y$ let $V(y)$ be the sum of
the squared stopped increments on the path ending at $y$. We may
include the initial and final times, since this only increases the
sum. On a given copy, between two successive stopping times, use
the increments
\[
           -2z_{s_i}\big(z(c)-z(v)\big)
                   \qquad (s_i\le \operatorname{depth}(v)<s_{i+1})
\]
to define an admissible function $G_z$ starting at zero, measuring
depth from the root of the copy. At each vertex $y=(r,v)$ of that
copy
\[
              G_z(y)=V(y)-z(y)^2+z(r,r)^2 .
\]
Indeed, the last interval in this identity is truncated at $y$.
This also describes the process when a path ends at an extra
terminal child. Tests on these paths are read on ordinary prefixes
until termination. The extra child contributes no further change.
Each increment of $G_z$ has absolute value at most $4$.

Given any finite probability mixture of tests, start at every
original root and take for $G$ the corresponding average of
$G_z$ on its copy. Make a new cut the first time $G\ge16$ at a
nonterminal vertex. Restart on the copy rooted at that vertex
using the same mixture of tests, and continue recursively. This
gives the bounds required of $G$. On every resulting block, at
its endpoint the mixture average of $V$ is at most $21$, and at
its initial vertex it is zero. In particular the mixture average of
$\int V\,dm_\pi$ is at most $21\sum_j w_j=49$.

There are only finitely many partitions, and we retain just those
admitting the indicated functions $G$. The finite minimax theorem,
first for any finite list of tests and then compactness of the
simplex of probability distributions on the retained partitions,
gives a distribution for which
\[
             \int V\,d\mathbb E_\pi m_\pi\le49
                        \qquad\text{for every test}.
\]
Normalize $\mathbb E_\pi m_\pi$ to obtain $\nu'$. This implies
\eqref{eq:stopped}.

For each retained partition fix witnessing functions $G$. Put
$R=1-G/16$ on each block. Define $F_\pi z$ at an original root $r$
to be $z(r,r)$. On a block starting at $r$, put
\[
 (F_\pi z)(w)= z(r,w)+
               \big((F_\pi z)(r)-z(r,r)\big)R(w).
\]
The two definitions agree at shared endpoints. This formula is
linear, gives an admissible function and satisfies $F_\pi J=I$.
On a block $|R|\le 17/16$, and at a next cut $|R|\le 1/4$.
Expanding the formula backwards at $e$, the coefficients of both
observations $(r_j,b_j),(r_j,r_j)$ have absolute values at most
$(17/16)w_j$. Indeed, to reach a previous block one picks up the
last factor $R(e)$ and a factor of absolute value at most $1/4$
at each intervening cut. At the original root the correction is
zero. Thus the sum of absolute coefficients is at most
$(17/16)(14/3)<5$. Taking $F=\mathbb E_\pi F_\pi$ proves both
the norm estimate and the asserted domination.
\end{proof}

We record a consequence of \eqref{eq:stopped}. In the next lemma
the probability $\lambda$ on observed paths need not be the law
given by the local probability weights of the tree.

\begin{lemma}\label{lem:tight}
Suppose \eqref{eq:stopped} holds with $\lambda$ in place of $\nu'$
and constant $A$. Let $d$ be a system of admissible real increments
with $|d|\le D$ and $\mathbb E_\lambda\sum_t d_t^2\le B$.
Write $S_t=\sum_{i=1}^t d_i$. Then
\[
 \lambda\{\max_t|S_t|\ge M\}
      \le \frac{2B}{M}+\frac{C A}{\sqrt M}
 \qquad\big(M\ge 100(1+D)^2\big)
\]
for a numerical constant $C$.
\end{lemma}

\begin{proof}
Set $h=M^{-1/2}$ and use the admissible increments
$-h\sin(h S_{t-1})d_t$ to form a process $Z$ starting from zero.
Stop it the first time $\sum_{i\le t}d_i^2\ge M/2$.
Up to and including that time, Taylor's formula gives
\[
   |Z_t-(\cos(hS_t)-1)|
            \le \tfrac12 h^2 \sum_{i\le t}d_i^2
            \le \tfrac14+\frac{D^2}{2M}.
\]
Hence $\|Z\|\le3$. The stopping event has probability at most
$2B/M$. Outside it, if $\max_t|S_t|\ge M$, all levels $j\pi/h$,
$0\le j\le\lfloor\sqrt M/\pi\rfloor$, are reached or exceeded
by $|S_t|$. At their successive first passages the overshoots are
at most $D$, so consecutive values of $Z$ differ by at least one.
Applying \eqref{eq:stopped} to these stopping times, with missing
passages placed at the end of the path, gives the result.
\end{proof}

\section{Sampling the increments}\label{sec:coarea}

We use the local restrictions of Lemma~\ref{lem:model}, including
the auxiliary children. We allow additional terminal children with
zero increment as in Lemma~\ref{lem:reset}, as well as one-point
trees. Let $\nu$ be a probability on the observed paths satisfying
\eqref{eq:stopped} with constant $A\ge1$. Write $\nu(c)$ for the
probability of passing through $c$, without conditioning on its
parent. For a function $g$ we write $d_g(c)=g(c)-g(v)$ at a child
$c$ of $v$. An array of increments is admissible if its restriction
to each set of children belongs to the prescribed subspace.

\begin{lemma}\label{lem:sample}
Let $m_c\ge0$ be weights on edges, indexed by the child, with
$\sum_c m_c\le1$. Given $0<\varepsilon<1$, there exist a positive
integer $l$ and a linear map $D$ from $\ell_\infty^l$ to admissible
increments such that, whenever $\|u\|_\infty\le1$,
\begin{equation}\label{eq:sampleenergy}
    \sup_c |(Du)(c)|\le20,\qquad
    \sum_c\nu(c)|(Du)(c)|^2\le C(A,\varepsilon).
\end{equation}
For each admissible $g$ of norm at most one there is a $u$ of
norm at most one satisfying
\begin{equation}\label{eq:sampleerror}
           \sum_c m_c|d_g(c)-(Du)(c)|\le\varepsilon .
\end{equation}
\end{lemma}

\begin{proof}
It suffices first to obtain the error bound $\varepsilon/2$ on
average for any fixed finite probability mixture of such $g$.
Put $\eta=\varepsilon/10$ and
$\delta=\varepsilon^2/(100\sqrt A)$.

At a fixed parent $v$ write $d_{j,b}$ for the ordinary increments
of $g$, and $\pm h_j$ for the auxiliary ones. Introduce the list
\[
  H_{2j+1}=h_j\quad(0\le j\le k),\qquad
  H_{2j}=h_{j-1}+d_{j,1}\quad(1\le j\le k).
\]
By \eqref{eq:localmodel}, $\Delta H_{2j}=d_{j,1}$ and
$\Delta H_{2j+1}=-d_{j,0}$, where $\Delta H_i=H_i-H_{i-1}$.
Write $c_i$ for the ordinary child corresponding to step
$i=2,\ldots,2k+1$, and $s_{2j}=1$, $s_{2j+1}=-1$.
For any list $P$ of the same length, let $B(P)$ have entries
$s_i\Delta P_i$ on $c_i$, entries $\pm P_{2j+1}$ on the auxiliary
pair at $j$, and zero on any extra child. Thus $B(H)=d_g$ locally,
and $B(P)$ is admissible precisely when
\[
                  L(P):=\sum_i s_i\Delta P_i=0.
\]
We have $|H_i|\le2$, since $|h_j|\le 1-|g(v)|$ and
$|d_{j,b}|\le 1+|g(v)|$.

Let $E_v$ be the mixture average of the local energy
$E_v(g)=\sum_i\nu(c_i)|d_g(c_i)|^2$ on ordinary children.
Taking consecutive integer times in \eqref{eq:stopped} gives
$\sum_v E_v\le A$. At $v$ call a member of the mixture eligible
if $E_v(g)\le E_v/\eta$. The ineligible members have total mixture
weight at most $\eta$.

We now choose a mesh independently of the member of the mixture.
Split the list at every step with $\nu(c_i)=0$. In each remaining
component place the indices successively on a real interval,
starting at zero, with distance $1/\nu(c_i)$ between consecutive
indices. Extend each list linearly between them, so that the sum of
$\int |H'|^2$ over these intervals equals $E_v(g)$. Place the
weight of each auxiliary child at its odd index and the weight
$m_{c_i}$ of each ordinary child at both endpoints of its step,
including the steps at which the list was split. Denote the
resulting measure on the disjoint intervals by $\mu_v$ and its
mass by $M_v$. We have $\sum_v M_v\le2$. By construction
\begin{equation}\label{eq:localmark}
 \sum_{c\text{ child of }v}m_c|B(P)(c)|
                         \le\int |P|\,d\mu_v .
\end{equation}

In each component start at the left endpoint $a$ and place the
next mesh point at the first real $b>a$ in the interval satisfying
$(b-a)\mu_v([a,b])\ge\delta^2$. If there is no such point,
finish. Otherwise continue from $b$. There are finitely many
points since each completed gap has length at least $\delta^2/2$.
On the completed gaps we have
\[
  (b-a)\mu_v((a,b))\le\delta^2,\qquad
  \sum_{[a,b]}\frac1{b-a}\le 2\delta^{-2}M_v .
\]
The sum here is over all components at $v$. On a final remainder
the first bound holds with the right endpoint included. Write
$I_v$ for linear interpolation of mesh values, extending constantly
on each final remainder and using the single given value on a
one-point component. We also use $I_v$ for the restriction of the
interpolant to the original indices. For mesh data $w$,
\begin{equation}\label{eq:meshenergy}
 \sum_i\nu(c_i)|\Delta(I_vw)_i|^2
       \le \int |(I_vw)'|^2
       \le 8\delta^{-2}M_v\|w\|_\infty^2 .
\end{equation}
The first inequality is Cauchy--Schwarz on the original steps
of positive mass. The second follows by summing the energy over
the completed gaps.

For the mesh values $w_g$ of $H$ put $P_g=I_v w_g$.
The interpolation error on each gap is at most the oscillation
of $H$ there, bounded by the square root of the length times the
$L^2$ norm of $H'$ there. As the error vanishes at mesh points,
\[
 \int |H-P_g|^2\,d\mu_v\le\delta^2 E_v(g).
\]
This holds also for the constant extension on the final remainder.

To impose the remaining scalar constraint choose an eligible
$g_*$ maximizing $|L(P_{g_*})|$. Denote its list by $H_*$.
Let $\Pi_v$ be a projection of norm at most two onto
$\ker(LI_v)$ in the space of mesh data. For a nonzero functional
this is obtained by subtracting a multiple of a unit vector on
which the norm is attained. For the zero functional use the
identity. Define the local map by
\[
           (w,t)\longmapsto B(4I_v\Pi_v w+t H_*).
\]
Its outputs are admissible. For $\|w\|_\infty,|t|\le1$ the list
has supremum norm at most ten, so every increment is bounded by
twenty. By \eqref{eq:meshenergy} the ordinary energy is bounded
by $C(\delta^{-2}M_v+E_v/\eta)$. Summing this bound and using
terminality of the auxiliary children proves \eqref{eq:sampleenergy}
for the direct sum of the local maps. Vertices having only a
zero increment require no data.

For an eligible $g$, let $t=L(P_g)/L(P_{g_*})$, setting $t=0$ if
the denominator vanishes. Then $|t|\le1$, and
$w=(w_g-tw_{g_*})/4$ has norm at most one and is fixed by $\Pi_v$.
The resulting list is $P_g-tP_{g_*}+t H_*$. By
\eqref{eq:localmark} and Cauchy--Schwarz its local error is at most
$2\delta\sqrt{M_v E_v/\eta}$. For an ineligible member simply
use zero data at $v$. Summing over the parents, the average error
is at most
\[
       2\eta\sum_c m_c +2\delta\sqrt{2A/\eta}
                \le\varepsilon/2 .
\]

To pass to one map for every $g$, take a finite
$\varepsilon/8$-net in the unit ball of admissible functions.
For each construction above, record its vector of errors on
the net, using the best unit-ball input for each net point.
Every probability distribution on the net gives average error
at most $\varepsilon/2$ for some construction. By compactness
of the probability simplex, finitely many constructions suffice
with the strict bound $3\varepsilon/4$. The finite minimax theorem
therefore gives a convex combination whose average error at each
net point is at most $3\varepsilon/4$. Take the corresponding
convex combination of the maps on independent input coordinates,
using the supremum norm on their direct sum. Convexity preserves
\eqref{eq:sampleenergy} and bounds the error at each net point
by $3\varepsilon/4$. Passing from the net to the ball gives \eqref{eq:sampleerror} for every $g$, since
taking increments has supremum norm at most two.
\end{proof}

\section{Reduction to finite forests}\label{sec:reduction}

Put $D=[0,1]^2$ with base point the origin. All integrals on $D$
are with respect to Lebesgue measure. We use complex exponentials
only in scalar tests of real operators.

\begin{lemma}\label{lem:reduce}
Suppose that $\operatorname{Lip}_0(M)$ is isomorphic to
$\operatorname{Lip}_0(\mathbb R^2)$. There are constants $c>0$ and
$C<\infty$ such that for every $N\ge100$ there is a finite forest
with the local restrictions of Lemma~\ref{lem:model}, a joint
probability law of $(x,z)$ on $D$ and observed paths in the forest,
and a vector $b=b(x,z)\in\mathbb R^2$ of norm at most one with the
following properties.
\begin{enumerate}
\item The law of $x$ has density at most $C$. The law of $z$
satisfies \eqref{eq:stopped} for all admissible functions.
\item For every admissible $g$ and every smooth divergence-free
vector field $\psi$ compactly supported in the interior of $D$,
\[
        \mathbb E\big[g(z)\,b\cdot\psi(x)\big]=0 .
\]
\item For every $100\le|\xi|\le N$,
\[
 \sup_{\|g\|\le1}
 \left|\mathbb E\left[e^{\mathrm i\xi\cdot x}g(z)\,
                      b\cdot\frac{\xi}{|\xi|}\right]\right|\ge c .
\]
Here $g(z)$ is the value at the last observed vertex. The test
functions in the last assertion can be chosen measurably in $\xi$.
\end{enumerate}
\end{lemma}

\begin{proof}
Restriction and composition with the coordinatewise nearest point
projection onto $D$ show that $Y=\operatorname{Lip}_0(D)$ is
complemented in $\operatorname{Lip}_0(\mathbb R^2)$. By
Lemma~\ref{lem:model} and the simultaneous restriction and limit
operators preceding it, there are bounded maps
\[
 A:Y\longrightarrow X^*,\qquad B:X^*\longrightarrow Y,
 \qquad BA=I_Y,\qquad
 X=\Big(\bigoplus_n W_n^*\Big)_{\ell_1},
\]
where $W_n$ are the finite scalar martingale spaces of that lemma.
We use $X^*=(\bigoplus_n W_n)_{\ell_\infty}$ and take $\|A\|=1$.

First we pass to finitely many trees. For $100\le|\xi|\le N$ set
$f_\xi(x)=|\xi|^{-1}\sin(\xi\cdot x)$ and $e_\xi=\xi/|\xi|$.
These functions form a compact subset of the unit ball of $Y$,
by continuity of their gradients in the uniform norm. On the square
mesh of step $1/m$ let $Q_m:Y\to Y_m$ be restriction to the grid,
where $Y_m$ is its Lipschitz space, and let $I_m:Y_m\to Y$ be
piecewise affine interpolation on the triangles obtained by drawing
one diagonal in each square. On each triangle the two partial
derivatives are differences along its horizontal and vertical legs
divided by the mesh size. Thus $\|I_m\|\le\sqrt2$ and
\[
 \|I_mQ_m f_\xi-f_\xi\|_Y\le C_0 N/m
\]
by the bound on the Hessian. Choose $m$ so that this is at most
$1/32$ throughout the annulus.

Choose a finite $\varepsilon$-net $(f_j)$ in this family. Apply the
principle of local reflexivity to the finite-dimensional subspace
$E=(Q_mB)^*(Y_m^*)\subset X^{**}$ and the span of the $Af_j$ in
$X^*$. We obtain $L:E\to X$ with $\|L\|\le2$ and
$\langle Af_j,Lv\rangle=v(Af_j)$ for $v\in E$. Let $P_s$ denote
truncation to the first $s$ summands of $X$, viewed as a projection
on $X$. Since $E$ has finite dimension,
\[
  \|(I-P_s)L(Q_mB)^*\|\longrightarrow0 .
\]
The adjoint of $P_sL(Q_mB)^*$ depends only on the first $s$
coordinates of its argument and has values in $Y_m$. Composing
it with $I_m$ gives a map $T:W(\mathcal T)\to Y$ of norm at most
$2\sqrt2\|B\|$, where $\mathcal T$ is the disjoint union of the
first $s$ trees. If $a_\xi$ is the restriction of $Af_\xi$ to
these trees, then for small enough $\varepsilon$ and large enough
$s$,
\[
       \|T a_\xi-f_\xi\|_Y\le 1/8
             \qquad(100\le|\xi|\le N).
\]
Indeed, before truncation the interpolated adjoint agrees with
$I_mQ_m$ on the net after composition with $A$, and all the
operator norms in this approximation are bounded independently of
$m,s$ and the net.

We test the gradients on the whole square. Since one coordinate
of $\xi$ has absolute value at least $|\xi|/\sqrt2$,
$|\int_D e^{2\mathrm i\xi\cdot x}\,dx|\le\sqrt2/|\xi|$. Hence
\begin{equation}\label{eq:finiteplane}
 \left|\int_D e^{\mathrm i\xi\cdot x} e_\xi\cdot
                 \nabla(T a_\xi)(x)\,dx\right|\ge1/4,
\end{equation}
using $\nabla f_\xi=e_\xi\cos(\xi\cdot x)$. In particular no
spatial weight is needed in the gradient representation below.

For each terminal vertex $e$ of $\mathcal T$ choose a measurable
vector function $K_e$ on $D$ so that
\[
 \nabla(Ta)(x)=\sum_e K_e(x)a(e),\qquad
 \sum_e |K_e(x)|\le C_1
\]
almost everywhere, with $C_1\ge1$ independent of $N$. The range of $T$ consists of functions affine on each
triangle of the fixed mesh. On the interior of a triangle each
coordinate of the gradient is a functional of norm at most
$\|T\|$ on the subspace of terminal values. Extend each such
functional by Hahn--Banach on each triangle separately, and
set the kernels to zero on the edges. This gives the representation
with $C_1=1+4\sqrt2\|B\|$.

Choose a probability $\nu$ on the leaves such that
$\nu(e)\ge C_1^{-1}\int_D|K_e(x)|\,dx$ for each $e$. Apply Lemma~\ref{lem:reset} to obtain the forest
$\mathcal S$, the maps $F,J$, the probability $\nu'$ and the
coefficients $a_{e,z}$. Identify the observation $z$ with its path
in $\mathcal S$. For $H_z=\sum_e a_{e,z}K_e$ we have
\begin{gather*}
  \nabla(TFg)(x)=\sum_z H_z(x)g(z),\\
  \sum_z|H_z(x)|\le5C_1,\qquad
  \int_D|H_z(x)|\,dx\le5C_1\nu'(z).
\end{gather*}
The middle bound uses the absolute row sum estimate in the proof
of Lemma~\ref{lem:reset}. Put
\[
 p_z(x)=\frac{|H_z(x)|}{5C_1}+\nu'(z)
               -\frac1{5C_1}\int_D|H_z(y)|\,dy .
\]
The nonnegative densities $p_z(x)\,dx$ define a joint probability
with path marginal $\nu'$ and spatial density at most two. Set
$b(x,z)=H_z(x)/(5C_1p_z(x))$ when $p_z(x)>0$ and zero otherwise.
For every bounded measurable vector field $\psi$,
\[
 \mathbb E\big[g(z)\,b\cdot\psi(x)\big]
       =\frac1{5C_1}\int_D\nabla(TFg)(x)\cdot\psi(x)\,dx .
\]
Integration by parts gives the second assertion. Finally take
$g=Ja_\xi$, which depends continuously on $\xi$ and has norm at most
one. Since $FJ=I$, \eqref{eq:finiteplane} proves the last assertion
with $c=1/(20C_1)$.
\end{proof}

\section{The value before the first hit}

The next estimate uses only the bound for squared changes at
successive stopping times. Given a square, we call the first time
its conditional probability reaches the chosen threshold a hit.

\begin{lemma}\label{lem:prehit}
Let $(x,z)$ have any joint probability law, where $x\in[0,1]^2$
and $z$ is an observed path in a finite forest. Let $b$ be a possibly
random vector of Euclidean norm at most one. Denote by $\mathcal F_t$
the information in the path through time $t$, with the root at time
zero. Continue all paths constantly to a common last time $T$.
Fix $0<\delta<1$ and a dyadic partition into squares $Q$ of side $r$, assigning
boundary points consistently, and let $Q(x)$ contain $x$. Put
\[
 p_t(Q)=\mathbb P(x\in Q\mid\mathcal F_t),\qquad
 \tau=\inf\{0\le t\le T:p_t(Q(x))\ge\delta\},
\]
with $\inf\varnothing=\infty$. Write $g_{\tau-}=0$ at $\tau=0$,
$g_{\tau-}=g_{\tau-1}$ at $1\le\tau\le T$, and $g_{\tau-}=g_T$
at $\tau=\infty$. Suppose that for each $\xi\in\mathbb R^2$ the
adapted process $g=g^\xi$ satisfies $|g_t|\le1$ and the estimate
\eqref{eq:stopped} with right hand side $A$ for all increasing
sequences of stopping times. Assume measurable dependence on $\xi$.
Then, writing $\mathop{\rm Av}_R$ for normalized integration over
$R\le |\xi|\le 2R$, we have
\[
 \lim_{\delta\downarrow0}\limsup_{R\to\infty}
 \mathop{\rm Av}_R
 \left|\mathbb E\big[e^{\mathrm i\xi\cdot x}b\,g^\xi_{\tau-}\big]\right|=0 .
\]
For fixed $r$ the estimates are uniform over all such data with the
same $A$. In particular the forest and the joint law may depend on $R$.
\end{lemma}

\begin{proof}
The time $\tau$ need not be a stopping time for the path filtration.
For any stopping time $s\le T$ independent of the frequency parameter,
consider the conditional measure
\[
 \mu_s(B)=\mathbb E\big[b\,\mathbf 1_{\{x\in B,\ \tau>s\}}
                    \mid\mathcal F_s\big].
\]
On each atom of $\mathcal F_s$ this vector measure has variation at
most one and variation at most $\delta$ on every square. Indeed, a
square whose conditional probability has already reached $\delta$ contributes
nothing. Write $K(u)=\mathop{\rm Av}_1 e^{\mathrm i\xi\cdot u}$ and
$\omega(a)=\sup_{|u|\ge a}|K(u)|$, so that $\omega(a)\to0$ by the
Riemann--Lebesgue lemma. Expanding the square of the norm and using
that a ball of radius $r/2$ meets at most nine squares, we get
\[
 \mathop{\rm Av}_R
 \left|\int e^{\mathrm i\xi\cdot y}\,d\mu_s(y)\right|^2
 \le 9\delta+\omega(Rr/2).
\]
Here the kernel in the double integral is $K(R(y-y'))$.

We next allow a stopping time $\sigma=\sigma_\xi\le T$ and an
$\mathcal F_\sigma$-measurable scalar $a=a_\xi$ with $|a|\le1$.
For $0\le t<T$ put
$u_t=\mathbb P(\tau=t+1\mid\mathcal F_t)$, so
$\mathbb E\sum_t u_t\le1$. Fix $\eta>0$. Starting at $l_1=0$,
form intervals $[l_j,s_j]$ of integer times by taking $s_j$ to be
the first $t\ge l_j$ with $t<T$ and $\sum_{v=l_j}^t u_v>\eta$,
or $T$ if there is no such $t$. If $s_j<T$, put $l_{j+1}=s_j+1$.
These endpoints are stopping times independent of $\xi$. Absent
intervals are disregarded, with their endpoints set to $T$.
The expected number of intervals is at most $1+1/\eta$.

On $D_j=\{l_j\le\sigma\le s_j\}$ for an existing interval,
replace $\mathbf 1_{\{\tau>\sigma\}}$ by
$\mathbf 1_{\{\tau>s_j\}}$. The total error in expectation is at most
$\eta$, since
\[
 \mathbb P(D_j,\ \sigma<\tau\le s_j)
 =\mathbb E\left[\mathbf 1_{D_j}\sum_{t=\sigma}^{s_j-1}u_t\right]
 \le\eta\mathbb P(D_j).
\]
Indeed $D_j\cap\{\sigma\le t<s_j\}$ is in $\mathcal F_t$. Also
$a\mathbf 1_{D_j}$ is $\mathcal F_{s_j}$-measurable. Keeping the
first $J$ intervals, conditioning at their right endpoints and
using Cauchy--Schwarz in the frequency variable gives
\[
 \mathop{\rm Av}_R\left|\mathbb E\big[
 e^{\mathrm i\xi\cdot x}b\, a\mathbf 1_{\{\tau>\sigma\}}\big]\right|
 \le \eta+\frac{1+1/\eta}{J}
            +J\sqrt{9\delta+\omega(Rr/2)} .
\]

Finally fix $\varepsilon>0$. Starting at $\sigma_0=0$, stop $g^\xi$
successively the first time its value differs from the preceding
stopped value by at least $\varepsilon$. By \eqref{eq:stopped} the
expected number of such changes is at most $A/\varepsilon^2$.
Keeping the initial value and the first $H$ changes gives an
approximation to $g^\xi_{\tau-}$ of the form
\[
 g^\xi_0\mathbf 1_{\{\tau>0\}}+
 \sum_{j=1}^H \Delta_j g^\xi\,\mathbf 1_{\{\tau>\sigma_j\}},
\]
where $\Delta_j g^\xi=g^\xi_{\sigma_j}-g^\xi_{\sigma_{j-1}}$
for a completed change. Missing times are placed at $T$ with
$\Delta_j g^\xi=0$. Its expected absolute error is at most
$\varepsilon+2A/(H\varepsilon^2)$. Apply the preceding estimate to
each term, allowing a factor two for the changes. Choose first
$\varepsilon$ small, then $H$ large, then $\eta$ small and $J$ large.
The remaining error tends to zero as $R\to\infty$ followed by
$\delta\downarrow0$. This proves the assertion.
\end{proof}

\section{Localization on the square}\label{sec:local}

We work with the laws in Lemma~\ref{lem:reduce}. Only the first
two properties will be used until the proof of the theorem.
We write $A$ for the constant in \eqref{eq:stopped}, which
can be taken equal to $32$. On prefixes of probability zero we
may define the conditional probabilities by any fixed probability
measure on the square, consistently across the grids.
For $u\in\mathbb R^2$ put $u^\perp=(-u_2,u_1)$ and for $\xi\ne0$
put $e_\xi=\xi/|\xi|$. We use the notation of
Lemma~\ref{lem:prehit} with $\delta$ fixed in $(0,1)$, writing
$\tau_i$ for the time at dyadic level $i$ (side $2^{-i}$).
For an individual square $Q$ at that level write
$\tau_Q=\inf\{t:p_t(Q)\ge\delta\}$. This is an ordinary stopping
time and $\tau_i=\tau_{Q_i(x)}$. We put $g_\infty=g_T$.
The information $\mathcal G_i$ consists of $Q_i(x)$, the observed
path up to $\tau_i\wedge T$, and whether a hit occurred.
Since hitting a square entails hitting its ancestors by the same
time, the times $\tau_i$ are nondecreasing and the fields
$\mathcal G_i$ are increasing. Set $v_i=\mathbb E[b\mid\mathcal G_i]$.
For any $j\ge i$,
\begin{equation}\label{eq:orthog}
     \mathbb E|v_j-v_i|^2=\mathbb E|v_j|^2-\mathbb E|v_i|^2 .
\end{equation}

Below, $g$ ranges over the real admissible unit ball. If
$\sigma$ is an ordinary stopping time and $a$ is a bounded scalar
known at that time, the terminal function
$a(g_T-g_\sigma)$ is admissible. Indeed one starts at zero and
retains only the increments after the stop, multiplied by $a$.
For a missing stop the function is zero. Complex multipliers are
handled by their real and imaginary parts.

\begin{lemma}\label{lem:transverse}
Fix $i$. Uniformly over these laws, $g$, and all
$\mathcal G_i$-measurable $|a|\le1$,
\[
 \left|\mathbb E\left[e^{\mathrm i\xi\cdot x}a\,
      e_\xi^\perp\cdot b\,(g_T-g_{\tau_i})\right]\right|
                     \longrightarrow0
                       \quad (|\xi|\to\infty).
\]
The same conclusion holds with $a=1$ and $g_T$ in place of
$g_T-g_{\tau_i}$.
\end{lemma}

\begin{proof}
For each square $Q$ use the multiplier for that label at
$\tau_Q$, with value zero on unused prefixes. The preceding stopping observation and the second
property of Lemma~\ref{lem:reduce} apply. Approximate
$\mathbf 1_Q$ in $L^1(D)$ by a smooth cutoff $\phi$ compactly
supported in the interior of $D$. Test against the field
\[
  \nabla^\perp\left(\frac{\phi(x)e^{\mathrm i\xi\cdot x}}{\mathrm i|\xi|}\right)
   =e^{\mathrm i\xi\cdot x}
       \left(\phi(x)e_\xi^\perp+
                  \frac{\nabla^\perp\phi(x)}{\mathrm i|\xi|}\right).
\]
The term with a derivative on the cutoff tends to zero and the
first error is bounded by a constant times the $L^1$ error by the
density bound. Sum over the finitely many squares. For the last
assertion use the same test with a cutoff approximating
$\mathbf 1_D$.
\end{proof}

\begin{lemma}\label{lem:late}
Fix $i,\delta$, a finite $R$ and $\eta>0$. There is an integer
$J>i$, independent of the law and the forest, with the following
property. For each $g$ as above there is an $i<j\le J$ such that
for every $|\xi|\le R$ and every $\mathcal G_i$-measurable scalar
$|a|\le1$,
\begin{align}
 &\left|\mathbb E\left[e^{\mathrm i\xi\cdot x}a
   \big(b(g_T-g_{\tau_i})-v_i(g_{\tau_j}-g_{\tau_i})\big)\right]\right|
 \nonumber\\
 &\hspace{35mm}\le \eta + 2(\mathbb E|v_J|^2-\mathbb E|v_i|^2)^{1/2}.
 \label{eq:late}
\end{align}
\end{lemma}

\begin{proof}
We first show that for a suitable $j$ the term with
$b(g_T-g_{\tau_j})$ is small in both coordinates, even with
the multiplier $a$. We give the choice of scales explicitly.

For $i<m<j$ and a square $Q$ of level $m$ let $\sigma_Q$ be
the first time any level $j$ subsquare of $Q$ is hit. Write
$\sigma=\sigma_{Q_m(x)}$. Then
\[
                     \tau_m\le\sigma\le\tau_j.
\]
For a fixed $Q$, on $\{\sigma_Q<\infty\}$ the value of $a$
corresponding to its level $i$ ancestor is known at $\sigma_Q$.
Indeed that ancestor has already been hit. Denote this multiplier
by $a_Q$, setting it to zero if the stop is missing.

Whenever the concentric open double of $Q$ is compactly contained
in the interior of $D$, take a smooth divergence-free field equal
to a prescribed coordinate vector on $Q$, supported in that double
and bounded by an absolute constant. To construct it, take the
rotated gradient of a linear function of $x-x_Q$, with $x_Q$
the center of $Q$, multiplied before differentiation by a rescaled
smooth cutoff. The pairing with
$a_Q(g_T-g_{\sigma_Q})$ is zero. Multiply each identity by
$e^{\mathrm i\xi\cdot x_Q}$ and sum. The omitted boundary squares
have probability $O(2^{-m})$. Replacing the phase on $Q$ by that
at its center costs $O(R2^{-m})$. As the doubles have bounded
overlap, the resulting bound is
\begin{equation}\label{eq:spill}
 \left|\mathbb E[e^{\mathrm i\xi\cdot x}a b(g_T-g_\sigma)]\right|
       \le C\big((1+R)2^{-m}+\mathbb P(B_{m,j})\big),
\end{equation}
where $B_{m,j}$ is the event that there exists a level $m$
square $Q\ne Q_m(x)$ with $x\in 2Q$ and $\sigma_Q<\infty$.
Here $2Q$ denotes the concentric open double of $Q$.

Let $\mathcal H_j(z)$ be the collection of level $j$ squares
hit along $z$. By conditioning at $\tau_Q$ for each such label,
\[
 \delta\,\mathbb E\#\mathcal H_j
 \le\sum_{Q\text{ of level }j}\mathbb P(x\in Q,\ \tau_Q<\infty)
 \le1 .
\]
For $0<\beta<1/4$, the probability that $x$ lies within
$\beta 2^{-m}$ of the level $m$ grid is at most $C\beta$.
Outside this event, $B_{m,j}$ implies that the center of some
$P\in\mathcal H_j$ has distance from $x$ between
$\beta 2^{-m}$ and $4\cdot2^{-m}$. For fixed $x,P$ this can
happen at most $C\log(2/\beta)$ times as $m$ varies.
Consequently
\begin{equation}\label{eq:spillsum}
 \frac1L\sum_{m=j-L}^{j-1}\mathbb P(B_{m,j})
 \le C\left(\beta+\frac{\log(2/\beta)}{\delta L}\right).
\end{equation}

Take $P_0$ consecutive disjoint bands of levels, each consisting
of $L+1$ integers $j-L,\dots,j$, starting above a level $m_0>i$.
For any $\gamma>0$, the expected number of these bands on which
the oscillation of $g$ between $\tau_{j-L}\wedge T$ and
$\tau_j\wedge T$ exceeds $\gamma$ is at most $4A/\gamma^2$.
In fact, mark successive changes of size at least $\gamma/2$
starting at time zero. By \eqref{eq:stopped} the expected number
of marks is at most $4A/\gamma^2$. An interval of oscillation
greater than $\gamma$ contains a mark strictly after its left
endpoint. This is a pathwise argument and does not require the
$\tau_j$ to be stopping times. The intervals have disjoint
interiors and are ordered. Choose a band for which the probability
of this oscillation is at most $4A/(P_0\gamma^2)$. For every $m$
in its first $L$ levels,
\[
    \mathbb E|g_\sigma-g_{\tau_j}|
                  \le\gamma+8A/(P_0\gamma^2).
\]
In this band choose $m$ by \eqref{eq:spillsum}. By taking $\beta$
and $\gamma$ small, then $L,P_0$ large, and $m_0$ sufficiently
large, \eqref{eq:spill} proves the required smallness with
error at most $\eta/2$. Take $J$ to be the last level of the
last band.

Finally $a(g_{\tau_j}-g_{\tau_i})$ is $\mathcal G_j$-measurable.
Replacing the exponential by its value at the level $j$ center
and then restoring it costs at most $C R 2^{-m_0}$, which we
take smaller than $\eta/2$. In between we may replace $b$ by
$v_j$ by conditional expectation. Replacing $v_j$ by $v_i$ now
costs at most the last term of \eqref{eq:late}, by
\eqref{eq:orthog} and Cauchy--Schwarz.
\end{proof}

\section{The increment at the first hit}

For an integrable function of the frequency let
\[
  \mathcal A_K F=\frac1K\sum_{s=1}^K\mathop{\rm Av}_{2^s} F .
\]
The following elementary observation allows us to test a whole
cube of coefficients at once.

\begin{lemma}\label{lem:angular}
Let $(\gamma_l)_{l=1}^p$ be finitely many real vector measures
on the square, with $\sum_l\|\gamma_l\|\le B$ in total variation.
Write
\[
 U(\xi)=\sup_{|a_l|\le1}\left|\sum_l a_l\widehat\gamma_l(\xi)\right|,
 \qquad
 V(\xi)=\sup_{|a_l|\le1}
 \left|e_\xi^\perp\cdot\sum_l a_l\widehat\gamma_l(\xi)\right|,
\]
where $a_l$ are real and the Fourier transform uses the positive
exponential. Then
\[
               (\mathcal A_K U)^2
                  \le B\big(4\mathcal A_K V+o(1)B\big),
\]
where $o(1)$ tends to zero as $K\to\infty$ independently of
the measures and their number.
\end{lemma}

\begin{proof}
For each vector measure $\gamma$ of variation at most one,
\[
 \mathcal A_K|\widehat\gamma|^2
       \le 2\mathcal A_K|e_\xi^\perp\cdot\widehat\gamma|^2+o(1).
\]
Expanding the squares gives a double integral against
$d\gamma(x)$ and $d\gamma(y)$ with matrix kernel
\[
 \frac1K\sum_{s=1}^K H(2^s(x-y)),\qquad
 H(t)=\mathop{\rm Av}_1
     e^{\mathrm i\xi\cdot t}\big(I-2e_\xi^\perp(e_\xi^\perp)^\top\big).
\]
This continuous function vanishes at zero by rotation invariance
and tends to zero at infinity by the Riemann--Lebesgue lemma.
The kernel therefore tends uniformly to zero, since only a
bounded number of the dilates of any point lie in a fixed compact
annulus. Apply the estimate to each nonzero measure divided by
its variation. Cauchy--Schwarz with weights $\|\gamma_l\|$ and
$|\widehat\gamma_l|\le\|\gamma_l\|$ give
\[
 (\mathcal A_K U)^2\le
 B\left(2\mathcal A_K\sum_l
          |e_\xi^\perp\cdot\widehat\gamma_l|+o(1)B\right).
\]
The sum is at most $2V$, by taking the signs of the real parts
and then of the imaginary parts.
\end{proof}

Define the random variable
\[
         J_i g=g_{\tau_i}-g_{\tau_i-}.
\]
It is the root value on an initial hit and zero on a missing hit.
For a random scalar $h$ write
$\Phi_\xi(h)=\mathbb E[e^{\mathrm i\xi\cdot x}b h]$.
In the next lemma suprema over laws are over the data with the
first two properties of Lemma~\ref{lem:reduce}, with fixed
density and stopping bounds. Suprema over $g$ are over the
admissible unit ball. These latter suprema are measurable by
finite dimensionality.

\begin{lemma}\label{lem:jump}
For every $\kappa>0$ one may fix $0<\delta<1$ so that for
every fixed level $i$,
\begin{equation}\label{eq:atstop}
 \limsup_{K\to\infty}\ \sup_{\rm laws}\,
  \mathcal A_K\sup_g|\Phi_\xi(g_{\tau_i})|<\kappa .
\end{equation}
\end{lemma}

\begin{proof}
Lemma~\ref{lem:prehit} bounds
$\mathcal A_K\sup_g|\Phi_\xi(g_{\tau_i-})|$, in the indicated
upper limit, by a number $r(\delta)$ tending to zero with
$\delta$, independently of the fixed level $i$. Indeed the proof
gives this uniformity once $2^s2^{-i}$ tends to infinity.
One may take measurable maximizers, or use a finite net.
The decomposition
\[
       J_i g=g_T-(g_T-g_{\tau_i})-g_{\tau_i-}
\]
and Lemma~\ref{lem:transverse} thus give
\begin{equation}\label{eq:transjump}
 \limsup_{K\to\infty}\ \sup_{\rm laws}\,
 \mathcal A_K\sup_g|e_\xi^\perp\cdot\Phi_\xi(J_i g)|
                 \le r(\delta).
\end{equation}

Fix $0<\varepsilon<1$ and apply Lemma~\ref{lem:sample} with
\[
 m_c=\mathbb P(1\le\tau_i\le T,\ \text{the vertex at }\tau_i
                                      \text{ is }c).
\]
Adjoin one independent scalar in $[-1,1]$ for each root to the
cube of that lemma. For any input $u$ in the enlarged cube,
let $S^u$ have these root values and increments $Du$ on the
other coordinates, and set $Z_u=J_i S^u$.
We have $|Z_u|\le20$, and for every $g$ some $u$ satisfies
$\mathbb E|J_i g-Z_u|\le\varepsilon$.

Although the values of $S^u$ need not be uniformly bounded,
Lemma~\ref{lem:tight} applied after subtracting the root values
shows that
\[
 \mathbb P\{\max_t|S^u_t|\ge M\}\le q_\varepsilon(M),
 \qquad q_\varepsilon(M)\longrightarrow0 .
\]
This is uniform in $u$, the law, $i$ and $\delta$. Stop at the
first such passage. The stopped function is admissible, of norm
at most $M+20$, and the change in its increment at the hit is at
most $20$ on the exceptional paths and zero elsewhere. Hence
\[
 \sup_u|e_\xi^\perp\cdot\Phi_\xi(Z_u)|
 \le (M+20)\sup_g|e_\xi^\perp\cdot\Phi_\xi(J_i g)|
                                      +20q_\varepsilon(M).
\]

The assignment $u\mapsto Z_u$ is linear before this last stopping.
For the coordinate vectors $u_l$ use the measures
$\gamma_l(E)=\mathbb E[\mathbf 1_{\{x\in E\}}b Z_{u_l}]$.
Their total variations sum to at most $20$, since pointwise
$\sum_l|Z_{u_l}|=\sup_u |Z_u|\le20$. Lemma~\ref{lem:angular}
and \eqref{eq:transjump} bound the left side of \eqref{eq:atstop}
by
\[
 r(\delta)+\varepsilon+
       \big(80((M+20)r(\delta)+20q_\varepsilon(M))\big)^{1/2}.
\]
Choose first $\varepsilon$ small, then $M$ large, and finally
$\delta$ small. The order of these choices is independent of $i$.
\end{proof}

\section{Proof of the main result}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Lemma~\ref{lem:notinfty} settles the first assertion. Suppose
the second assertion fails and take laws as in
Lemma~\ref{lem:reduce} with $N\to\infty$. Fix $\kappa<c/3$ and
use the $\delta$ from Lemma~\ref{lem:jump}. By passing to a
subsequence, indexed by $n$, suppose that
\[
       a_i=\lim_{n\to\infty}\mathbb E_n |v_i|^2
\]
exists at every level. The sequence $(a_i)$ increases to some
$a_\infty\le1$. We keep the index $n$ implicit on random variables
and write $\Phi_{\xi,n}$ for the corresponding expectation.

We show that, for $0<\lambda<1/2$ and every fixed $i$,
\begin{align}
 &\limsup_{K\to\infty}\limsup_{n\to\infty}
    \mathcal A_K\sup_g
       |e_\xi\cdot\Phi_{\xi,n}(g_T-g_{\tau_i})|
 \nonumber\\
 &\hspace{20mm}\le C\lambda+
         2(1+\lambda^{-1})\sqrt{a_\infty-a_i}.
 \label{eq:tailfinal}
\end{align}
To see this, fix $K$ and $\eta>0$. Use Lemma~\ref{lem:late}
with $R=2^{K+1}$. On the event
$|e_\xi^\perp\cdot v_i|\ge\lambda |v_i|$ with $v_i\ne0$, put
\[
            w=\frac{e_\xi\cdot v_i}{e_\xi^\perp\cdot v_i},
\]
and put $w=0$ elsewhere. Apply \eqref{eq:late} with
$a=1$ and $a=\lambda w$, using the same $j$ for both.
Writing $h=g_T-g_{\tau_i}$, we obtain
\begin{align*}
 |e_\xi\cdot\Phi_{\xi,n}(h)|
 &\le |e_\xi^\perp\cdot\Phi_{\xi,n}(wh)|
       +2\mathbb E_n\big[|v_i|\mathbf 1_{\{
            |e_\xi^\perp\cdot v_i|<\lambda |v_i|\}}\big]\\
 &\quad +(1+\lambda^{-1})
 \left(\eta+2\sqrt{\mathbb E_n|v_J|^2-\mathbb E_n|v_i|^2}\right).
\end{align*}
The angular average of the second term is at most $C\lambda$,
since the direction in each annulus is uniform. The first term
is bounded uniformly by Lemma~\ref{lem:transverse} times
$\lambda^{-1}$ and tends to zero in the averages as $K\to\infty$.
Crucially $J$ is fixed when $n\to\infty$, so that the difference
under the square root tends to $a_J-a_i\le a_\infty-a_i$.
Letting $\eta$ decrease to zero proves \eqref{eq:tailfinal}.

Choose $\lambda$ small and then $i$ large enough to make
\eqref{eq:tailfinal} less than $c/3$. With this fixed level,
Lemma~\ref{lem:jump} shows that
\[
 \limsup_{K\to\infty}\limsup_{n\to\infty}
   \mathcal A_K\sup_g |e_\xi\cdot\Phi_{\xi,n}(g_T)|<2c/3.
\]
For each fixed $K$, the frequency upper bound in
Lemma~\ref{lem:reduce} eventually exceeds $2^{K+1}$. All but
a bounded number of the $K$ annuli then have the lower bound
$c$ from that lemma. This is a contradiction.
\end{proof}

\section*{Acknowledgments}

GPT-Astra 6.3 generated the entire manuscript, including the mathematical
arguments, proofs and \LaTeX{} source. The author obtained the manuscript
only after an initial request to solve the problem and a series of
follow-up prompts. The author's role was limited to providing these
prompts. The author contributed no original mathematical work or text.

\end{document}